\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Pos}{\mathbb{Z}_{>0}}
\newcommand{\OddSq}{\mathrm{OddSq}}
\newcommand{\PSq}{\mathrm{PSq}}
\newcommand{\Sq}{\mathrm{Sq}}

\newcommand{\Prime}{\mathrm{P}}
\newcommand{\lean}[1]{\texttt{#1}}

\title{Equations in addition and the sum-of-divisors function are undecidable}
\author{David R. Jones}
\email{davidrjones77@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $\sigma(n)$ denote the sum of the positive divisors of $n$. We give an elementary proof, formalized in the Lean~4 proof assistant, that there is no algorithm which decides whether a single equation $s=t$, where $s$ and $t$ are terms built from variables, natural-number constants, addition and $\sigma$, has a solution in the natural numbers; the same holds over the positive integers. Equivalently, the existential theory of $\langle \N; +, \sigma, 0, 1\rangle$ is undecidable, and multiplication is existentially definable in this structure. (That multiplication is first-order definable in this structure is classical, going back to Putnam.) The existential definability of multiplication from addition and $\sigma$, and from addition with the primes and the squares, was proved earlier by Pasten in his 2014 thesis. We claim no novelty for any result in this article; any claim of novelty would need independent checking by peer review. The proof is elementary: beyond the theorem of Davis, Putnam, Robinson and Matiyasevich it uses only the multiplicativity of $\sigma$, unique factorization and the infinitude of the primes (and, for the integers, Lagrange's four-square theorem). Its main ingredient is an \emph{anchoring lemma}, which recovers the squaring function on all of $\N$ from the squares of the primes together with the set of odd squares. A second ingredient, the one-sided test $\sigma(2N)\ge 2\sigma(N)+1$ with equality exactly at the powers of $2$, combines any finite system of such equations into a single equation in which $\sigma$ is nested at most twice. The argument also shows that the existential theories of $\langle\N;+,\mathrm{P},\mathrm{Sq}\rangle$, $\langle\N;+,\tau\rangle$ and $\langle\Z;+,\mathrm{P},\mathrm{Sq}\rangle$ are undecidable, where $\mathrm{P}$ is the set of primes, $\mathrm{Sq}$ the set of squares and $\tau$ the number-of-divisors function. The main theorems, together with the DPRM theorem on which they rest, have been formalized in the Lean~4 proof assistant.
\end{abstract}

\maketitle

\section{Introduction}

Hilbert's tenth problem asked for an algorithm deciding whether a polynomial equation with integer coefficients has an integer solution. By the work of Davis, Putnam, Robinson and Matiyasevich \cite{DPR61,Mat70,Davis73} no such algorithm exists: every computably enumerable subset of $\N$ is Diophantine. In logical terms, the existential theory of $\langle\N;+,\times,0,1\rangle$ is undecidable. Presburger \cite{Pres29} showed that the full first-order theory of $\langle\N;+\rangle$ is decidable, and much work since has asked which expansions of Presburger arithmetic by a ``weak'' form of multiplication remain decidable; see the survey of B\`es \cite{Bes02}.

For the existential fragment, the best-known question of this kind is B\"uchi's problem \cite{Lip90,PPV10}: a positive answer would make multiplication existentially definable in $\langle\Z;+,\mathrm{Sq},0,1\rangle$, where $\mathrm{Sq}$ is the set of squares, and so make the existential theory of that structure undecidable. Vojta \cite{Voj00} showed that the Bombieri--Lang conjecture implies a positive answer. A recent preprint of OpenAI \cite{OAI26} (December 2026, not refereed; its authors report a Lean verification) proves the strong Bombieri--Lang conjecture; by Vojta's theorem this gives a positive answer to B\"uchi's problem, with a length that is not explicit, and hence the undecidability of the existential theory of $\langle\Z;+,\mathrm{Sq},0,1\rangle$. More generally, Pasten and Vidaux \cite{PV16} showed that a conjecture of Caporaso, Harris and Mazur implies that, for every integer-valued polynomial $F$ of degree at least $2$, multiplication on $\Z$ is positive-existentially definable from addition and the range of $F$; they note that their hypothesis follows from the Bombieri--Lang conjecture by a theorem of Pacelli, so in view of \cite{OAI26} their result no longer needs a conjecture. Earlier, and unconditionally, Pasten \cite{Pas14} (Chapter~8) proved that multiplication is positive-existentially definable over $\Z$ from addition together with the squares and the primes (his Theorem~195), and from addition and the divisor function, or addition and $\sigma$ with $\sigma(n)=0$ for $n\le 0$ (his Corollary~197). For the full first-order theory, the problem for $+$ and $\sigma$ is not new: Putnam \cite{Put57} showed that addition and the set of squares define multiplication, and since an odd number $x$ is a square exactly when $\sigma(x)$ is odd, multiplication is first-order definable in $\langle\N;+,\sigma\rangle$ and in $\langle\N;+,\tau\rangle$; both structures appear in Korec's list of structures that define $+$ and $\times$ \cite[items 3.8, 3.9 of Section 2]{Kor01}. Their first-order theories are therefore undecidable. The definitions obtained in this way use universal quantifiers, and the results of this article concern the existential fragment. Karimov, Nieuwveld and Ouaknine \cite{KNO26} recently proved that the full first-order theory of $\langle\N;0,1,<,\sigma\rangle$ is undecidable. In the other direction, the existential theory of Presburger arithmetic expanded with the sets of powers of two integers $\alpha,\beta>1$ is decidable \cite{KLNOW25}.

The theorems below are stated for the record of what is proved and formalized here. Theorems~A and~C are due, over $\Z$, to Pasten \cite{Pas14}; the proofs given here are independent and work over $\N$ and the positive integers. Throughout, $\sigma(n)=\sum_{d\mid n}d$ for $n\ge 1$ and $\sigma(0)=0$. A \emph{$(+,\sigma)$-term} is built from variables and natural-number constants by $+$ and $\sigma$, with arbitrary nesting; a $(+,\sigma)$-equation is an equation $s=t$ between two such terms.

\begin{mainA}
Multiplication is existentially definable in $\langle\N;+,\sigma,0,1\rangle$. Consequently the existential theory of this structure is undecidable: there is no algorithm which decides, for every finite system of $(+,\sigma)$-equations, whether it has a solution in $\N$. The same holds for solutions in the positive integers, and no algorithm decides whether such a system has only finitely many solutions.
\end{mainA}

Hilbert asked about a single equation rather than a system. For polynomials the two questions coincide, because $P_1=\dots=P_k=0$ is equivalent to $P_1^2+\dots+P_k^2=0$; this step needs multiplication, which is not available here. Nevertheless, a short additional step (for which we claim no novelty) gives:

\begin{mainB}
Every finite system of $(+,\sigma)$-equations can be transformed effectively into a single $(+,\sigma)$-equation, with one additional variable for each equation of the system, such that an assignment satisfies the system if and only if it extends to a solution of the single equation. Consequently there is no algorithm which decides whether a single $(+,\sigma)$-equation has a solution in $\N$, or in the positive integers. This remains true for equations in which $\sigma$ is nested at most twice.
\end{mainB}

The proof of Theorem~A uses $\sigma$ in two ways only: $\sigma(n)=n+1$ exactly when $n$ is prime, and, for odd $n$, $\sigma(n)$ is odd exactly when $n$ is a square. The same argument therefore applies to the primes and squares directly, and to the number-of-divisors function~$\tau$.

\begin{mainC}
The existential theories of the structures $\langle\N;+,\Prime,\mathrm{Sq},0,1\rangle$, $\langle\N;+,\tau,0,1\rangle$ and $\langle\Z;+,\Prime,\mathrm{Sq},0,1\rangle$ are undecidable, and multiplication is existentially definable in the first two. More generally, in any expansion of $\langle\N;+,0,1\rangle$ by finitely many unary or binary relations in which the primes and the odd squares are existentially definable, multiplication is existentially definable.
\end{mainC}

Without the primes, undecidability of the existential theory of $\langle\Z;+,\mathrm{Sq},0,1\rangle$ follows from the positive answer to B\"uchi's problem described above \cite{OAI26,Voj00}; combined with Lemma~\ref{lem:oddsq}, that answer also gives another route to the existential definability of multiplication in $\langle\N;+,\sigma,0,1\rangle$. Xiao \cite{Xiao24} has also announced a proof of B\"uchi's problem, and Bacik et al.\ \cite{Bac26} derive from it undecidability results for bounded-variable fragments with the square predicate. The proofs in this article use none of these results. For the full first-order theory of $\langle\N;+,\Prime\rangle$, undecidability was proved by Nieuwveld \cite{Nie26}, earlier results being conditional on Dickson's conjecture \cite{BJW93}. Closest in form to our results is a theorem of C\'egielski, Richard and Vsemirnov \cite{CRV06}: for every function $f$ in a class $C(k,d,n_0)$ defined there, multiplication is existentially definable from $+$, $1$ and $x\mapsto xf(x)$, so the existential theory of $\langle\N;+,1,x\mapsto xf(x)\rangle$ is undecidable.

\paragraph{Novelty.} We claim no novelty for any result in this article, and any claim that a result or proof here is new would need independent checking by peer review. Theorems~A and~C are due to Pasten \cite{Pas14}. His proof is close to ours: both use $\sigma$ in the same two ways (Lemmas~\ref{lem:prime} and~\ref{lem:oddsq}) and certify a lower bound from primes near a given size; Pasten then pins squares with a three-term lemma (his Theorem~193), and this article with the anchoring lemma (Lemma~\ref{lem:anchor}). An earlier version of this article (8--16 December 2026) wrongly stated that Theorems~A, B and~C had not appeared in the literature; our search had missed Pasten's thesis.

\subsection*{Method} The squares of primes are existentially definable from $+$ and $\sigma$ by a short argument (Section~\ref{sec:window}). The key step is to pass from squaring on the primes to squaring on all of $\N$. This is done by the \emph{anchoring lemma} (Lemma~\ref{lem:anchor}): an odd square $X$ which is known to satisfy $X\ge r^2$, is determined exactly as $X=x^2$ by the single extra condition that $X+4x+4$ is an odd square, provided $x\le 2r+2$. Taking a prime $r>4h$, one anchors $(r+2h)^2$ and $(r+4h)^2$ and recovers $h^2$ from the identity $8h^2=r^2+(r+4h)^2-2(r+2h)^2$. For Theorem~B, the identity $\sigma(2N)=2\sigma(N)+\sigma(m)$, with $m$ the odd part of $N$, yields an equation which holds identically as an inequality and becomes an equality exactly at the powers of $2$; since equality of two numbers reduces to three such conditions, all equations of a system can be added into one.

\subsection*{Formalization} Theorems A, B and C, and the DPRM theorem in the form used here, have been formalized in Lean~4 \cite{Lean4} with the Mathlib library \cite{Mathlib20}; see Section~\ref{sec:lean}.

\subsection*{Organization} Section~\ref{sec:prelim} fixes notation. Sections \ref{sec:primes}--\ref{sec:mult} define primes, odd squares, squares of primes, squaring and multiplication. Section~\ref{sec:thmA} proves Theorems A and C, and Section~\ref{sec:single} proves Theorem~B. Section~\ref{sec:lean} describes the formalization and Section~\ref{sec:open} lists open problems.

\section{Preliminaries}\label{sec:prelim}

We write $\N=\{0,1,2,\dots\}$. A relation $R\subseteq\N^k$ is \emph{existentially definable} in a structure $\mathcal M=\langle\N;\dots\rangle$ if there is a formula $\exists\bar y\,\varphi(\bar x,\bar y)$, with $\varphi$ a conjunction of atomic formulas of the language of $\mathcal M$, such that $R=\{\bar x:\mathcal M\models\exists\bar y\,\varphi(\bar x,\bar y)\}$. For the languages considered here, existential formulas may also use $\le$ and finite conjunctions, since $u\le v$ is equivalent to $\exists k\,(u+k=v)$. The \emph{existential theory} of $\mathcal M$ is the set of existential sentences true in $\mathcal M$; for $\langle\N;+,\sigma,0,1\rangle$, deciding it amounts to deciding the solvability of finite systems of $(+,\sigma)$-equations.

\begin{theorem}[DPRM \cite{DPR61,Mat70,Davis73}]\label{thm:dprm}
Every computably enumerable set $S\subseteq\N$ is Diophantine: there are polynomials $P,Q$ with coefficients in $\N$ such that $a\in S$ if and only if $\exists\bar y\in\N^m\ P(a,\bar y)=Q(a,\bar y)$. In particular, solvability of polynomial equations over $\N$ is undecidable.
\end{theorem}

Writing a polynomial equation with nonnegative coefficients and introducing a new variable for every partial sum and product shows that a structure $\langle\N;+,\dots\rangle$ in which the graph of multiplication is existentially definable has an undecidable existential theory, and that every computably enumerable set is existentially definable in it.

\section{Primes and odd squares}\label{sec:primes}

The proof of Theorem~A uses $\sigma$ only to define two sets, the primes and the odd squares; everything after this section is built from these two sets and addition.

\begin{lemma}\label{lem:prime}
For $n\in\N$, $\sigma(n)=n+1$ if and only if $n$ is prime.
\end{lemma}

\begin{proof}
For $n=0$ and $n=1$ both sides fail. For $n\ge2$, $\sigma(n)-n$ is the sum of the proper divisors of $n$, which equals $1$ exactly when $1$ is the only proper divisor.
\end{proof}

\begin{lemma}\label{lem:oddsq}
For odd $n$, $\sigma(n)$ is odd if and only if $n$ is a square. Hence the set of odd squares is defined by
\[\OddSq(n)\ :\Longleftrightarrow\ \exists j\,\exists k\ \bigl[\,n=2j+1\ \wedge\ \sigma(n)=2k+1\,\bigr].\]
\end{lemma}

\begin{proof}
All divisors of an odd $n$ are odd, so $\sigma(n)\equiv\tau(n)\pmod 2$, and $\tau(n)$ is odd exactly when $n$ is a square, since the divisors $d\neq\sqrt n$ pair off as $\{d,n/d\}$.
\end{proof}

\section{Squares of primes}\label{sec:window}

We first obtain squaring on the primes; Section~\ref{sec:anchor} extends it to all of $\N$.

\begin{lemma}[prime window]\label{lem:window}
Let $q\ge 7$ be prime. The only odd square $y$ such that $y+8q$ and $y+16q+8$ are also odd squares is $y=(2q-1)^2$.
\end{lemma}

\begin{proof}
For $y=(2q-1)^2$ we have $y+8q=(2q+1)^2$ and $y+16q+8=(2q+3)^2$. Conversely, write $y=a^2$ and $y+8q=b^2$ with $a,b$ odd and $0<a<b$. Then $b-a=2u$ and $b+a=2v$ with $0<u<v$, and $4uv=8q$, so $uv=2q$. Since $q$ is an odd prime, $(u,v)=(1,2q)$ or $(2,q)$, giving $a=2q-1$ or $a=q-2$. In the second case
\[y+16q+8=(q-2)^2+16q+8=q^2+12q+12,\]
and $(q+5)^2<q^2+12q+12<(q+6)^2$ because $q\ge 7$; so $y+16q+8$ is not a square.
\end{proof}

\begin{corollary}\label{cor:psq}
The relation $\PSq(q,Y)$, ``$q$ is a prime with $q\ge 7$ and $Y=q^2$'', is existentially definable in $\langle\N;+,\sigma,0,1\rangle$ by
\[\sigma(q)=q+1\ \wedge\ q\ge 7\ \wedge\ \exists y\,\bigl[\OddSq(y)\wedge\OddSq(y+8q)\wedge\OddSq(y+16q+8)\wedge 4Y+1=y+4q\bigr].\]
\end{corollary}

\begin{proof}
By Lemmas \ref{lem:prime} and \ref{lem:window}, the formula holds exactly when $q\ge7$ is prime and $4Y+1=(2q-1)^2+4q=4q^2+1$.
\end{proof}

\section{The anchoring lemma and squaring}\label{sec:anchor}

\begin{lemma}[anchoring lemma]\label{lem:anchor}
Let $r,x\in\N$ with $x\le 2r+2$. If $X$ is an odd square with $X\ge r^2$, and $X+4x+4$ is an odd square, then $X=x^2$.
\end{lemma}

\begin{proof}
Write $X=a^2$ and $X+4x+4=b^2$ with $a,b$ odd. Then $a\ge r$ and $b>a$, so $b=a+2k$ with $k\ge1$, and $b^2-a^2=4k(a+k)=4x+4$, that is, $k(a+k)=x+1$. If $k\ge2$ then $x+1\ge 2(a+2)\ge 2r+4$, contradicting $x\le 2r+2$. Hence $k=1$ and $a=x$.
\end{proof}

\begin{remark}
The bound $x\le 2r+2$ is sharp: for $r=5$ and $x=13$, the odd square $X=25$ satisfies $X\ge r^2$ and $X+4x+4=81$, but $X\neq x^2$.
\end{remark}

\begin{theorem}\label{thm:sq}
The graph of squaring is existentially definable in $\langle\N;+,\sigma,0,1\rangle$. Explicitly, $H=h^2$ if and only if there are $r,R,X,X'$ with
\begin{gather*}
\PSq(r,R)\ \wedge\ r>4h,\\
\OddSq(X)\ \wedge\ X\ge R\ \wedge\ \OddSq\bigl(X+4(r+2h)+4\bigr),\\
\OddSq(X')\ \wedge\ X'\ge R\ \wedge\ \OddSq\bigl(X'+4(r+4h)+4\bigr),\\
8H+2X=R+X'.
\end{gather*}
\end{theorem}

\begin{proof}
Suppose the conditions hold. Then $r$ is prime, $R=r^2$, and $r+2h\le r+4h<2r$. By Lemma~\ref{lem:anchor} with $x=r+2h$ and with $x=r+4h$, we get $X=(r+2h)^2$ and $X'=(r+4h)^2$, and therefore
\[8H=R+X'-2X=r^2+(r+4h)^2-2(r+2h)^2=8h^2.\]
Conversely, given $h$, choose a prime $r$ with $r\ge 4h+7$, which exists since there are infinitely many primes. Put $R=r^2$, $X=(r+2h)^2$, $X'=(r+4h)^2$. Since $r$ is odd, $X$, $X'$, $X+4(r+2h)+4=(r+2h+2)^2$ and $X'+4(r+4h)+4=(r+4h+2)^2$ are odd squares, and all conditions hold.
\end{proof}

\section{Multiplication}\label{sec:mult}

\begin{theorem}\label{thm:mul}
The graph of multiplication is existentially definable in $\langle\N;+,\sigma,0,1\rangle$:
\[z=xy\ \Longleftrightarrow\ \exists a\,\exists b\,\exists c\ \bigl[\Sq(x+y,a)\wedge\Sq(x,b)\wedge\Sq(y,c)\wedge a=b+c+2z\bigr],\]
where $\Sq(h,H)$ is the formula of Theorem~\ref{thm:sq}.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:sq}, $a=(x+y)^2$, $b=x^2$, $c=y^2$, and $(x+y)^2=x^2+y^2+2xy$.
\end{proof}

\section{Proof of Theorems A and C}\label{sec:thmA}

\begin{proof}[Proof of Theorem A]
By Theorem~\ref{thm:mul} and the remark after Theorem~\ref{thm:dprm}, every computably enumerable set is existentially definable in $\langle\N;+,\sigma,0,1\rangle$, and the translation from polynomial equations to finite systems of $(+,\sigma)$-equations is computable and preserves solvability. Hence solvability of such systems is undecidable.

\emph{Positive integers.} In the formulas above, $\sigma$ is applied only to terms that take values $\ge1$ under every assignment: primality may be written as $n=m+1\wedge\sigma(m+1)=m+2$, and the odd-square condition as $n=2j+1\wedge\sigma(2j+1)=2k+1$. After naming subterms, the system consists of linear equations and equations $\sigma(v)=w$ in which $v$ is a variable that takes only positive values on solutions. Keep each such $v$, and substitute $x=x'-1$ for every other variable $x$; each equation then becomes, after collecting constants on one side, an equation in the new variables in which all constants are positive. The resulting system has a solution in $\Pos$ if and only if the original system has a solution in $\N$, and the transformation is computable.

\emph{Finiteness.} Given a system $E$, add a new variable $w$ that occurs in no equation of $E$. The new system has infinitely many solutions if $E$ is solvable, and none otherwise. So deciding finiteness would decide solvability (cf.\ \cite{Dav72}).
\end{proof}

\begin{proof}[Proof of Theorem C]
In $\langle\N;+,\Prime,\mathrm{Sq},0,1\rangle$, the odd squares are defined by $\mathrm{Sq}(n)\wedge\exists j\,(n=2j+1)$, and the proofs of Lemma~\ref{lem:window}, Corollary~\ref{cor:psq}, Lemma~\ref{lem:anchor} and Theorems \ref{thm:sq} and \ref{thm:mul} use $\sigma$ only through Lemmas~\ref{lem:prime} and~\ref{lem:oddsq}. They therefore go through verbatim; the same holds in any expansion of $\langle\N;+,0,1\rangle$ in which the primes and the odd squares are existentially definable. For $\tau$ (with $\tau(0)=0$): $\tau(n)=2$ exactly when $n$ is prime, and for odd $n$, $\tau(n)$ is odd exactly when $n$ is a square, so the primes and the odd squares are existentially definable in $\langle\N;+,\tau,0,1\rangle$. Over $\Z$, take a system over $\N$ in the language $+,\Prime,\mathrm{Sq}$ and add, for every variable $x$, the conditions $x=a_1+a_2+a_3+a_4$ with each $a_i$ a square. In $\Z$ these conditions force $x\ge0$, and by Lagrange's four-square theorem every $x\ge0$ satisfies them. Here $\Prime$ is the set of positive primes. On non-negative integers, $\Prime$ and $\mathrm{Sq}$ agree with their counterparts on $\N$, so the new system is solvable in $\Z$ exactly when the original one is solvable in $\N$.
\end{proof}

\section{Single equations}\label{sec:single}

\begin{lemma}\label{lem:pow2}
For every $N\ge1$, $\sigma(2N)\ge 2\sigma(N)+1$, with equality if and only if $N$ is a power of $2$.
\end{lemma}

\begin{proof}
Write $N=2^km$ with $m$ odd. By multiplicativity, $\sigma(N)=(2^{k+1}-1)\sigma(m)$ and $\sigma(2N)=(2^{k+2}-1)\sigma(m)$, so
\[\sigma(2N)=2\sigma(N)+\sigma(m).\]
Since $\sigma(m)\ge1$, with equality exactly when $m=1$, the claim follows.
\end{proof}

\begin{lemma}\label{lem:eqgadget}
For $a,b\in\N$, $a=b$ if and only if there is $c\in\N$ such that $a+c+1$, $b+c+1$ and $(a+c+1)+(b+c+1)$ are all powers of $2$.
\end{lemma}

\begin{proof}
If $2^i+2^j=2^k$ with $i<j$, then $2^j<2^i+2^j<2^{j+1}$, which is impossible; so the first two numbers are equal and $a=b$. Conversely, if $a=b$ take $c=2^{a+1}-a-1\ge1$; the three numbers are $2^{a+1}$, $2^{a+1}$ and $2^{a+2}$.
\end{proof}

\begin{theorem}\label{thm:single}
Let $s_1=t_1,\dots,s_m=t_m$ be $(+,\sigma)$-equations in the variables $\bar x$, let $c_1,\dots,c_m$ be new variables, and put
\[A_i=s_i+c_i+1,\qquad B_i=t_i+c_i+1,\qquad C_i=A_i+B_i .\]
Let $S$ and $T$ be the $(+,\sigma)$-terms
\begin{align*}
S&=\sum_{i=1}^m\bigl[\sigma(2A_i)+\sigma(2B_i)+\sigma(2C_i)\bigr],&
T&=\sum_{i=1}^m\bigl[2\sigma(A_i)+2\sigma(B_i)+2\sigma(C_i)+3\bigr],
\end{align*}
where $2U$ abbreviates $U+U$. Then $S\ge T$ under every assignment, and for every $\bar x\in\N^n$,
\[s_i(\bar x)=t_i(\bar x)\ \text{for all }i\quad\Longleftrightarrow\quad\exists\bar c\in\N^m\ \ S(\bar x,\bar c)=T(\bar x,\bar c).\]
\end{theorem}

\begin{proof}
Every $A_i,B_i,C_i$ is at least $1$, so by Lemma~\ref{lem:pow2}, $S-T$ is a sum of $3m$ nonnegative terms of the form $\sigma(2N)-2\sigma(N)-1$. Hence $S=T$ if and only if every $A_i$, $B_i$, $C_i$ is a power of $2$. For fixed $\bar x$, by Lemma~\ref{lem:eqgadget} a choice of $c_i$ making $A_i$, $B_i$, $C_i$ powers of $2$ exists if and only if $s_i(\bar x)=t_i(\bar x)$.
\end{proof}

\begin{proof}[Proof of Theorem B]
The map $(s_i=t_i)_i\mapsto(S=T)$ of Theorem~\ref{thm:single} is computable and preserves solvability, so Theorem~A gives undecidability over $\N$. Over $\Pos$ the same construction works, since $c_i=2^{a+1}-a-1$ is positive. For the bound on nesting, apply the construction to systems of the three atomic forms $x+y=z$, $x=k$ and $\sigma(x)=y$, which suffice for Theorem~A by naming every subterm. Then each $s_i$ and $t_i$ contains $\sigma$ at most once, applied to a variable, and $S$ and $T$ apply $\sigma$ to terms of depth at most one.
\end{proof}

\begin{corollary}\label{cor:re}
For every computably enumerable set $W\subseteq\N$ there is a single $(+,\sigma)$-equation $e(x_0,\bar y)$ such that $a\in W$ if and only if $e(a,\bar y)$ has a solution in $\bar y$. For every consistent, computably axiomatized theory extending Peano arithmetic (in which $\sigma$ is expressed by its usual arithmetical definition) there is a single $(+,\sigma)$-equation without solutions whose unsolvability the theory does not prove.
\end{corollary}

\begin{proof}
The first statement follows from Theorem~\ref{thm:dprm}, Theorem~\ref{thm:mul} and Theorem~\ref{thm:single}. The second follows from the first in the usual way, applied to a computably enumerable set which is not computable.
\end{proof}

\begin{example}
The pairs $(m,n)$ with $\sigma(m)=\sigma(n)=m+n$, the amicable pairs together with the pairs $(n,n)$ with $n$ perfect and the pair $(0,0)$, are the solutions of two equations. By Theorem~\ref{thm:single} they are exactly the pairs for which one equation in $m,n,c,d$ is solvable. For $(m,n)=(220,284)$ one may take $c=d=7$, since $\sigma(220)=\sigma(284)=504=2^9-8$.
\end{example}

\section{Formalization}\label{sec:lean}

Theorems A, B and C are formalized in Lean~4 (version 4.28.0) with Mathlib, in the repository \url{https://github.com/davidrjones77/plus-sigma-undecidable}. The development contains no unproved statements, and every main theorem depends only on the three standard axioms of Lean's logic (propositional extensionality, the axiom of choice and quotient soundness). Table~\ref{tab:lean} lists the main statements.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.52\textwidth}@{}}
\toprule
Lean name & Content \\
\midrule
\lean{PlusSigma.primeS\_iff}, \lean{oddSq\_iff}, \lean{psq\_iff} & Lemmas \ref{lem:prime}, \ref{lem:oddsq}, Corollary \ref{cor:psq}\\
\lean{PlusSigma.anchor} & Lemma \ref{lem:anchor}\\
\lean{PlusSigma.sq\_iff}, \lean{mul\_iff} & Theorems \ref{thm:sq}, \ref{thm:mul}\\
\lean{DPRM.dprm}, \lean{DPRM.hilbert\_tenth\_unsolvable} & Theorem \ref{thm:dprm} (unary form)\\
\lean{PSH10.flat\_undecidable}, \lean{flat\_pos\_undecidable} & Theorem A for systems given as data, over $\N$ and $\Pos$\\
\lean{PSH10.plusSigma\_finiteness\_}\linebreak\lean{undecidable} & Finiteness part of Theorem A\\
\lean{PSH10.plusSigma\_re} & Computably enumerable sets are $(+,\sigma)$-definable\\
\lean{PSH10.single\_of\_system} & Theorem \ref{thm:single}\\
\lean{PSH10.single\_undecidable}, \lean{single\_pos\_undecidable} & Theorem B, equations given as data\\
\lean{PSH10.single\_depth\_two\_undecidable}, \lean{single\_pos\_depth\_two\_undecidable} & Theorem B for nesting depth at most two\\
\lean{PSH10.single\_re} & First part of Corollary \ref{cor:re}\\
\lean{FlatLang.mulDef\_of\_primes\_oddSq} & Multiplication from primes and odd squares, in any expansion by finitely many unary or binary relations\\
\lean{FlatLang.primeSq\_mulDef}, \lean{tau\_mulDef} & Multiplication in $\langle\N;+,\Prime,\mathrm{Sq}\rangle$ and $\langle\N;+,\tau\rangle$\\
\lean{FlatLang.primeSq\_undecidable}, \lean{tau\_undecidable}, \lean{primeSqInt\_undecidable} & Theorem C, atomic formulas\\
\lean{FlatLang.primeSqTerm\_undecidable}, \lean{tauTerm\_undecidable}, \lean{primeSqTermInt\_undecidable} & Theorem C, arbitrary terms\\
\lean{FlatLang.totient\_two\_mul\_eq\_iff} & $\varphi(2n)=n$ exactly at the powers of $2$ (Section~\ref{sec:open})\\
\bottomrule
\end{tabular}
\caption{Main statements of the formalization.}\label{tab:lean}
\end{table}

The decision problems are stated as properties of systems or equations given as data. For Theorems A and C, a system is a list of atomic formulas coded by Mathlib's standard encodings of sums, products and lists. For Theorem B, terms are coded by an explicit bijection with $\N$ (a variable $x$ has code $4x$, a constant $n$ has code $4n+1$, a sum has code $4\langle a,b\rangle+2$ and $\sigma$ of a term has code $4a+3$, where $\langle\cdot,\cdot\rangle$ is Mathlib's pairing function), and undecidability is the statement that the set of codes of solvable equations is not computable in Mathlib's sense. The reductions in the proofs of Theorems A, B and C are formalized as computable many-one reductions. The second part of Corollary~\ref{cor:re}, a standard consequence of the first, is not formalized.

The formalization includes a proof of the DPRM theorem in its unary form, built on Carneiro's Lean proof that exponentiation is Diophantine \cite{Car18}. Complete formal proofs of DPRM had earlier been given in Coq \cite{LWF19} and Isabelle \cite{AFP-DPRM}, and, in Lean~4 with Mathlib, by Freer \cite{Freer26}, whose development also covers the many-dimensional form, both directions, and Hilbert's original question over $\Z$.

\section{Open problems}\label{sec:open}

\begin{question}\label{q:depth}
Is solvability decidable for single equations
\[a_1\sigma(L_1)+\dots+a_k\sigma(L_k)=L_0,\]
where the $a_i$ are integers and the $L_i$ are affine forms (linear forms plus a constant) in the variables with coefficients in $\N$, that is, for equations in which $\sigma$ is not nested?
\end{question}

The equation of an odd perfect number, $\sigma(2j+1)=4j+2$, has this form. Equations of this form can express any finite conjunction of linear equations, primality conditions and power-of-$2$ conditions on linear forms, by Lemmas \ref{lem:prime}, \ref{lem:pow2} and the argument of Theorem~\ref{thm:single}. For instance, for $Q\ge1$,
\[\sigma(2Q)+\sigma(Q+1)=2\sigma(Q)+Q+3\]
holds if and only if $Q$ is a power of $2$ and $Q+1$ is prime. So an effective decision procedure for Question~\ref{q:depth} would decide the existence of a sixth Fermat prime, and of an odd perfect number.

\begin{question}
Is the existential theory of $\langle\N;+,\varphi,0,1\rangle$ undecidable, where $\varphi$ is Euler's function? The primes are defined by $\varphi(n)=n-1$, but $\varphi(n)$ is even for $n>2$, so parity does not detect squares; by the anchoring lemma, an existential definition of the odd squares would suffice. The construction of Theorem~\ref{thm:single} would apply unchanged, since $\varphi(2n)\le n$ for $n\ge1$, with equality exactly when $n$ is a power of $2$.
\end{question}

\begin{question}
Is the existential theory of $\langle\N;<,\sigma,0,1\rangle$, the structure of \cite{KNO26}, undecidable?
\end{question}

\begin{question}
For which arithmetic functions $f$ is the existential theory of $\langle\N;+,f,0,1\rangle$ undecidable? By the anchoring lemma it suffices that $f$ existentially defines the odd squares and the graph of squaring on an infinite set of odd numbers.
\end{question}

\section*{Acknowledgements}
The results, proofs, Lean formalization and text were developed with substantial assistance from the AI system Claude (Anthropic). The author checked the work and is responsible for its content.

\end{document}